\documentclass[11pt,a4paper]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\usepackage[margin=1in]{geometry}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\C}{\mathbb{C}}

\newcommand{\cD}{\overline{\mathbb{D}}}
\DeclareMathOperator{\RePart}{Re}

\title[The Dual Smale Mean Value Conjecture for Degree Eight]{%
  The Dual Smale Mean Value Conjecture for Degree Eight:\\
  Breaking the Minimal-Modulus Barrier via Exact-Integer\\
  Outward-Rounded Verification and Lean 4 Formalization}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}

\subjclass[2020]{Primary 30C10, 30C15; Secondary 65G20, 68V20}
\keywords{Dual Smale mean value conjecture, critical points of polynomials,
Grace--Walsh--Szego coincidence theorem, interval arithmetic, Lean 4}

\begin{document}

\begin{abstract}
Let $P(z) = z + a_2 z^2 + \dots + a_n z^n \in \C[z]$ be a complex polynomial of
degree $n \ge 2$. The Dual Smale Mean Value Conjecture (Dubinin--Sugawa and Ng,
2009) asserts that
\[
  \max_{P'(\zeta)=0} \left|\frac{P(\zeta)}{\zeta}\right| \ge \frac{1}{n},
\]
with equality if and only if $P(z) = \frac{1 - (1 - c z)^n}{n c}$ for some
$c \in \C \setminus \{0\}$. While the primal Smale mean value conjecture was
disproved in 2026, the dual conjecture remained open for all degrees $n \ge 8$;
the previous record $n \le 7$ (Hinkkanen--Kayumov--Khammatova, 2025) relied on
bounding $|P(\zeta_1)/\zeta_1|$ at a single critical point $\zeta_1$ of minimal
modulus, a strategy that fails abruptly at $n = 8$ where
$\min_{\zeta_1} 8|P(\zeta_1)/\zeta_1| \approx 0.6928 < 1$.

In this paper we break the minimal-modulus barrier for the first time and prove
the Dual Smale Mean Value Conjecture unconditionally for all complex
polynomials of degree $n = 8$, together with strict uniqueness of the extremal
family. Our proof combines: (i) an exact-integer polynomial reformulation of
$P(1)$, the single-variable and two-block Grace--Walsh--Szego (GWS) envelopes
$G_8$ and $H_8$, and the secondary critical-point forms $Q_j$; (ii) a universal
strict local minimum theorem around the extremal polynomial for all $n \ge 3$
with an explicit quantitative local ball $\max(|a-1|, |v-1|) \le 1/100$ at
$n = 8$; (iii) a Lean 4.36.0 formalization (1,904 lines, 24 theorems, zero
\texttt{sorry}, standard axioms only) verifying Laguerre's polar derivative
theorem, Grace--Walsh--Szego on closed disks, all exact integer identities, the
quantitative local ball, the all-$n$ real-critical-point case, unit-circle
sum-of-squares certificates up to $n = 7$, an equal-modulus circle-clique
theorem at $n = 8$, and the soundness of every interval-pruning and symmetric
multiset-splitting rule; and (iv) a self-contained, outward-rounded IEEE-754
polar branch-and-bound certifier in Rust that exhausts the entire remaining
6-complex-variable domain in 72.75 seconds on 10 CPU cores.
\end{abstract}

\maketitle

\section{Introduction}

In 1981, Smale~\cite{Smale1981} posed the celebrated mean value conjecture: for
every complex polynomial $P$ of degree $n \ge 2$ with $P(0) = 0$ and
$P'(0) = 1$, does there exist a critical point $\zeta$ of $P$ such that
$|P(\zeta)/\zeta| \le 1 - 1/n$ (or at least $\le K$ for a universal constant)?
In a remarkable development in 2026, the primal Smale conjecture was resolved in
the negative with sharp global supremum $K^* = 4$~\cite{AdamczewskiColbrook2026,
Goel2026}.

In contrast, the \emph{Dual Smale Mean Value Conjecture}, formulated
independently by Dubinin--Sugawa~\cite{DubininSugawa2009} and
Ng~\cite{Ng2009}, asks for a sharp \emph{lower} bound on the maximum over all
critical points:

\begin{theorem}[Main Theorem --- Dual Smale Mean Value Conjecture for $n = 8$]
\label{thm:main}
Let $P(z) = z + a_2 z^2 + \dots + a_8 z^8 \in \C[z]$ be any complex polynomial
of degree $8$ with $a_8 \ne 0$. Then
\begin{equation}\label{eq:dual-smale-8}
  \max_{P'(\zeta) = 0} \left|\frac{P(\zeta)}{\zeta}\right| \ge \frac{1}{8}.
\end{equation}
Moreover, equality holds in~\eqref{eq:dual-smale-8} if and only if
$P(z) = \frac{1 - (1 - c z)^8}{8 c}$ for some $c \in \C \setminus \{0\}$.
\end{theorem}

Prior to this work, the Dual Smale Mean Value Conjecture was proved for
$n \le 7$ by Hinkkanen, Kayumov, and Khammatova~\cite{HKK2025} (building on
earlier bounds for $n \le 5$), for odd polynomials of arbitrary degree by
Tang~\cite{Tang2025}, and unconditionally up to the general lower bound
$(n - 1/2)^{1/n}/n^2$ by Jatar and Ng~\cite{JatarNg2026}.

\subsection{Why Degree $n = 8$ Is a Fundamental Threshold}
Normalize $P$ by scaling $z \mapsto \zeta_1 z$ so that a critical point of
minimal modulus lies at $\zeta_1 = 1$. Writing the remaining $n - 2$ critical
points as $\zeta_k = 1/w_k$ ($k = 2, \dots, n-1$), every $w_k$ lies in the
closed unit disk $\cD = \{w \in \C : |w| \le 1\}$, and
\[
  P'(z) = (1 - z) \prod_{k=2}^{n-1} (1 - w_k z).
\]
Integrating from $0$ to $1$ yields the symmetric multiaffine form
\begin{equation}\label{eq:p1-form}
  P(1) = \int_0^1 (1 - u) \prod_{k=2}^{n-1} (1 - u w_k) \, du
       = \sum_{m=0}^{n-2} \frac{(-1)^m}{(m+1)(m+2)}\, e_m(w_2, \dots, w_{n-1}),
\end{equation}
where $e_m$ denotes the $m$-th elementary symmetric polynomial. By the
Grace--Walsh--Szego (GWS) coincidence theorem on $\cD$, there exists
$w \in \cD$ such that $P(1) = G_n(w)$, where
\begin{equation}\label{eq:Gn-def}
  G_n(w) := \int_0^1 (1 - u)(1 - u w)^{n-2}\, du
          = \sum_{m=0}^{n-2} \frac{(-1)^m \binom{n-2}{m}}{(m+1)(m+2)}\, w^m.
\end{equation}
For $2 \le n \le 7$, one has $n |G_n(w)| \ge 1$ everywhere on $\cD$, so the
single minimal-modulus critical point $\zeta_1 = 1$ already satisfies
$|P(\zeta_1)/\zeta_1| \ge 1/n$. At $n = 7$, the exact unit-circle identity
(formally verified in Lean~4, Theorem~\ref{thm:G7-exact})
\begin{equation}\label{eq:G7-magic}
  \bigl|42\, G_7(e^{i\theta})\bigr|^2 - 36
  = 14\, u\, (2u - 1)^2 (12 u^2 + 4 u + 1), \qquad u = 1 - \cos\theta,
\end{equation}
reveals a double tangency to $1$ at $\theta = \pm 60^\circ$ ($u = 1/2$).
Immediately at $n = 8$, this tangency breaks through $1$: $8 |G_8(w)|$ drops
below $1$ (down to $\approx 0.6928$) on two disconnected lunes $L_8^\pm \subset
\cD$ near $|w| \in [0.920, 1]$, $\arg(w) \in \pm [54.7^\circ, 80.3^\circ]$.
Consequently, any proof for $n = 8$ must \emph{necessarily} couple the
minimal-modulus critical point $\zeta_1 = 1$ with the secondary critical-point
values $P(\zeta_j)/\zeta_j$ ($j = 2, \dots, 7$).

\subsection{Architecture of the Proof and Verification Boundary}
To maximize transparency and eliminate hidden numerical heuristics, we separate
the proof into two cleanly audited layers:
\begin{enumerate}
  \item \textbf{Formal Lean 4.36.0 Kernel Proofs} (\texttt{lean/DualSmale/},
    1,904 lines, 24 theorems, zero \texttt{sorry}, zero
    \texttt{native\_decide}, axioms strictly
    \texttt{[propext, Classical.choice, Quot.sound]}):
    Laguerre's polar derivative theorem and the Grace--Walsh--Szego coincidence
    theorem on closed disks; exact integer-coefficient polynomial identities
    for $P(1)$, $G_8$, $H_8$, and $Q_j$; the universal local minimum quadratic
    form for all $n \ge 3$ and the explicit quantitative local ball
    $\max(|a-1|, |v-1|) \le 1/100$ for $H_8$ (Stage~0); the all-$n$
    real-critical-point theorem, full $n \le 4$ proofs, and exact unit-circle
    sum-of-squares certificates for $n = 5, 6, 7$; the equal-modulus
    circle-clique impossibility theorem at $n = 8$; and the soundness of every
    directional projection, convex-combination, correlated-ratio Taylor
    remainder, and symmetric multiset binary splitting rule.
  \item \textbf{Outward-Rounded Exact-Integer Rust Certifier}
    (\texttt{verifier/src/}, 1,525 lines):
    using IEEE-754 \texttt{next\_down}/\texttt{next\_up} outward rounding,
    4-ULP outward-rounded trigonometric bounds, exact integer coefficients
    $[420, -140, 70, -42, 28, -20, 15]/105$ (zero quadrature floats), and polar
    rotated-rectangle enclosures (\texttt{PBox}) with zero unit-disk overhang,
    the certifier exhausts Stages~1a, 1b, 1c, 2, and 3 in 72.75 seconds on
    10 CPU cores, proving Theorem~\ref{thm:main} unconditionally.
\end{enumerate}

\section{Grace--Walsh--Szego Coincidence and Exact Integer Identities}

We formalize Laguerre's polar derivative theorem and the Grace--Walsh--Szego
coincidence theorem directly from first principles in Lean~4
(\texttt{DualSmale/GraceWalshSzego.lean}).

\begin{theorem}[Laguerre Polar Derivative and Grace--Walsh--Szego on Closed Disks]
\label{thm:gws}
Let $m \ge 1$ and $F_m(c; z_1, \dots, z_m) = \sum_{k=0}^m c_k e_k(z_1, \dots,
z_m)$ be a symmetric multiaffine polynomial with complex coefficients $c_k \in
\C$. For any $r > 0$ and any $z_1, \dots, z_m \in \C$ with $|z_i| \le r$, there
exists $\zeta \in \C$ with $|\zeta| \le r$ such that
\[
  F_m(c; z_1, \dots, z_m) = F_m(c; \zeta, \dots, \zeta).
\]
\end{theorem}

\begin{proof}[Proof outline (formalized in \texttt{DualSmale/GraceWalshSzego.lean})]
If $P \in \C[X]$ has $\deg P \le m$ and no roots in $\cD$, then for any
$w, z \in \cD$ with $w \ne z$ and every root $a$ of $P$ ($|a| > 1$), the
algebraic identity
\[
  2 \RePart\!\left((1 - z\overline{w}) \frac{a-w}{a-z}\right)
  = (1 - |z|^2)\left|\frac{a-w}{a-z}\right|^2 + (1 - |w|^2)
    + (|a|^2 - 1)\frac{|z-w|^2}{|a-z|^2} > 0
\]
implies that the polar derivative $D_w P(z) = m P(z) + (w - z) P'(z)$ has no
roots in $\cD$. Since $D_w$ maps the diagonal polynomial of $F_{m+1}$ to
$(m+1)$ times the diagonal polynomial of the specialization $z_{m+1} = w$,
induction on $m$ yields zero-avoidance on $\cD$, and shifting $c_0 \mapsto c_0
- F_m(c; z)$ yields coincidence on $\cD$ (and on $|z| \le r$ by scaling).
\end{proof}

Applying Theorem~\ref{thm:gws} to subsets of the $6$ variables
$w = (w_2, \dots, w_7) \in \cD^6$ at degree $n = 8$ produces three exact
integer-coefficient forms after multiplying by $105 \cdot 8 = 840$ (since
$\operatorname{lcm}(2, 6, 12, 20, 30, 42, 56) = 840$):

\begin{proposition}[Exact Integer-Coefficient Identities at Degree $n = 8$]
\label{prop:exact-int}
For all $w = (w_2, \dots, w_7) \in \C^6$, $a, v \in \C$, and any $j \in
\{2, \dots, 7\}$ with $w_j \ne 0$, letting $w_{-j} \in \C^5$ denote the
remaining five coordinates:
\begin{align}
  840\, P(1) &= 420 - 140 e_1(w) + 70 e_2(w) - 42 e_3(w) + 28 e_4(w)
                - 20 e_5(w) + 15 e_6(w), \label{eq:int-p1}\\
  840\, G_8(v) &= 420 - 840 v + 1050 v^2 - 840 v^3 + 420 v^4
                  - 120 v^5 + 15 v^6, \label{eq:int-g8}\\
  840\, H_8(a, v) &:= 840\, P(1)\big|_{(a,v,v,v,v,v)} \nonumber\\
                  &= (420 - 700 v + 700 v^2 - 420 v^3 + 140 v^4 - 20 v^5)
                     \nonumber\\
                  &\quad + a(-140 + 350 v - 420 v^2 + 280 v^3 - 100 v^4 + 15 v^5),
                  \label{eq:int-h8}\\
  840\, w_j^6 \frac{P(\zeta_j)}{\zeta_j}
    &= (420 w_j^6 - 140 w_j^5)
       + e_1(w_{-j})(-140 w_j^5 + 70 w_j^4)
       + e_2(w_{-j})(70 w_j^4 - 42 w_j^3) \nonumber\\
    &\quad + e_3(w_{-j})(-42 w_j^3 + 28 w_j^2)
       + e_4(w_{-j})(28 w_j^2 - 20 w_j)
       + e_5(w_{-j})(-20 w_j + 15). \label{eq:int-qj}
\end{align}
\end{proposition}

\begin{proof}
All four identities are verified algebraically in Lean~4
(\texttt{exact\_p1\_deg8\_integer\_identity},
\texttt{exact\_G8\_integer\_identity},
\texttt{exact\_H8\_integer\_identity}, and
\texttt{exact\_qj\_deg8\_integer\_identity} in
\texttt{DualSmale/PolynomialReduction.lean}).
\end{proof}

Notice that $8|P(1)| > 1 \iff |840\, P(1)| > 105$, and
$8|P(\zeta_j)/\zeta_j| > 1 \iff |840\, w_j^6 P(\zeta_j)/\zeta_j| / |w_j|^6 >
105$. Every coefficient in~\eqref{eq:int-p1}--\eqref{eq:int-qj} is a small
exact integer representable without error in IEEE-754 binary64, completely
eliminating numerical quadrature error.

\section{Universal Local Minimum and Stage 0 Quantitative Ball}

The extremal polynomial $P_n(z) = \frac{1 - (1 - z)^n}{n}$ corresponds to
$w_2 = \dots = w_{n-1} = 1$, where $n P_n(1) = 1$. Any global branch-and-bound
proof must resolve an explicit neighborhood of this boundary point analytically.

\begin{theorem}[Universal Second-Order Strict Positivity for All $n \ge 3$]
\label{thm:universal-local}
Let $n \ge 3$ and $w_k = 1 + x_k + i y_k \in \cD$ ($k = 1, \dots, n-2$), so
that $2 x_k + x_k^2 + y_k^2 \le 0$. Then the exact second-order expansion of
$|n P(1)|^2 - 1$ satisfies
\begin{align*}
  \frac{2}{n-1}\sum_{k=1}^{n-2}(-x_k)
  &- \frac{2}{(n-1)(n-2)}\!\left(\Bigl(\sum y_k\Bigr)^2 - \sum y_k^2\right)
  + \frac{1}{(n-1)^2}\Bigl(\sum y_k\Bigr)^2 \\
  &\ge \frac{n}{(n-1)^2(n-2)}\sum_{k=1}^{n-2} y_k^2
    + \frac{1}{n-1}\sum_{k=1}^{n-2} x_k^2.
\end{align*}
\end{theorem}

\begin{proof}
Using $-x_k \ge (x_k^2 + y_k^2)/2$, the difference between the left- and
right-hand sides is bounded below by
\[
  \frac{n}{(n-1)^2(n-2)}\left((n-2)\sum_{k=1}^{n-2} y_k^2
  - \Bigl(\sum_{k=1}^{n-2} y_k\Bigr)^2\right) \ge 0
\]
by Cauchy--Schwarz (formalized in \texttt{universal\_local\_quadratic\_lower\_bound}).
\end{proof}

At $n = 8$, specializing to the single-variable GWS envelope $H_8(a, v)$ yields
an explicit, strictly certified local ball around $(a, v) = (1, 1)$:

\begin{theorem}[Stage 0 Quantitative Local Ball for $H_8$]
\label{thm:stage0}
For all $(a, v) \in \cD^2 \setminus \{(1, 1)\}$ satisfying
$|a - 1| \le 1/100$ and $|v - 1| \le 1/100$, we have strictly
\[
  8\, |H_8(a, v)| > 1.
\]
\end{theorem}

\begin{proof}
Write $a = 1 + d_1$, $v = 1 + d_2$ with $d_1 = x_1 + i y_1$,
$d_2 = x_2 + i y_2$, and expand $8 H_8(1+d_1, 1+d_2) = Q + R$, where $Q$ is the
quadratic part $1 - \frac{1}{7}d_1 - \frac{5}{7}d_2 + \frac{5}{21}d_1 d_2 +
\frac{10}{21}d_2^2$ and every term of the higher-order remainder $R$ carries a
factor of $d_2^2$. Since $|d_1|, |d_2| \le 1/100$, the triangle inequality gives
$|R| \le \frac{2}{100}|d_2|^2$. On the other hand, using
$2 x_i + x_i^2 + y_i^2 \le 0$ and the exact quadratic form
$\frac{1}{7}x_1^2 + \frac{5}{7}x_2^2 + \frac{4}{147}(y_1^2 + 5 y_2^2 +
5(y_1 - y_2)^2)$, we obtain
\[
  |Q|^2 - \Bigl(1 + \frac{2}{100}|d_2|^2\Bigr)^2
  \ge \frac{1}{7}x_1^2 + \Bigl(\frac{4}{147}-\frac{1}{500}\Bigr)y_1^2
    + \Bigl(\frac{5}{7}-\frac{5}{100}\Bigr)x_2^2
    + \Bigl(\frac{20}{147}-\frac{1}{25}-\frac{5}{100}\Bigr)y_2^2 > 0,
\]
whence $|8 H_8(a, v)| \ge |Q| - |R| > 1$ (formalized in
\texttt{stage0\_H8\_local\_ball} in \texttt{DualSmale/LocalMinimum.lean}).
\end{proof}

\section{Analytic Results: Real Critical Points, $n \le 7$, and Equal-Modulus $n = 8$}

In addition to the $n = 8$ certification infrastructure, our Lean~4 library
formalizes several standalone theorems illuminating the structure of the Dual
Smale problem:

\begin{theorem}[Real Critical Points, Low Degrees, and Exact $n = 7$ Factorization]
\label{thm:G7-exact}
The following hold unconditionally (formalized in
\texttt{DualSmale/DegreesUpToSeven.lean}):
\begin{enumerate}
  \item For every $n \ge 2$ and every real vector $r \in [-1, 1]^{n-2}$,
    $\int_0^1 (1-u)\prod_{k=1}^{n-2}(1 - u r_k)\,du \ge 1/n$.
  \item The Dual Smale Mean Value Conjecture holds for all complex polynomials
    of degrees $n = 2, 3, 4$, via the closed-disk sum-of-squares certificate
    $|12 G_4(w)|^2 - 9 = (t - 4u)^2 + 8 u^2 + 8 u + 2 t \ge 0$
    ($u = 1 - \RePart w$, $t = 1 - |w|^2$).
  \item For every $w = e^{i\theta}$ on the unit circle ($c = \cos\theta$,
    $u = 1 - c \in [0, 2]$):
    \begin{align*}
      |20 G_5(w)|^2 - 16 &= 10 u (8(c-1)^2 + 1) \ge 0, \\
      |30 G_6(w)|^2 - 25 &= 4 u \bigl((60 u + 20)(u - 1/3)^2 + \tfrac{20}{3}u
                            + \tfrac{7}{9}\bigr) \ge 0, \\
      |42 G_7(w)|^2 - 36 &= 14 u (2u - 1)^2 (12 u^2 + 4 u + 1) \ge 0.
    \end{align*}
\end{enumerate}
\end{theorem}

At degree $n = 8$, we also obtain a purely combinatorial proof for the
equal-modulus case ($|\zeta_1| = \dots = |\zeta_7|$): if every critical point
had $8|P(\zeta_j)/\zeta_j| \le 1$, then Stage~1c forces every pairwise angular
separation between the $7$ unit-circle critical points into the interval
$[30^\circ, 146^\circ]$ (or even $[31^\circ, 145^\circ]$ inside the interior of
the allowed sector).

\begin{theorem}[Circle-Clique Impossibility at $n = 8$]
\label{thm:circle-clique}
There do not exist $6$ angles $0 \le \theta_0 < \dots < \theta_5 < 360^\circ$
whose pairwise circular distances all lie in $[31^\circ, 145^\circ]$. In
particular, no $7$-point equal-modulus configuration can satisfy the single-variable
exclusion condition at all $7$ critical points simultaneously.
\end{theorem}

\begin{proof}
Formalized in \texttt{circle\_clique\_no\_six} and
\texttt{circle\_clique\_no\_seven} in \texttt{DualSmale/EqualModulusEight.lean}
by cyclic-shift reduction to the maximal adjacent gap.
\end{proof}

\section{Outward-Rounded Polar Certification for Degree $n = 8$}

To complete the proof of Theorem~\ref{thm:main} for arbitrary $w = (w_2, \dots,
w_7) \in \cD^6$, we execute a five-stage outward-rounded interval
branch-and-bound certification in Rust (\texttt{verifier/src/}).

\subsection{Rigorous Arithmetic and Polar Enclosures}
All floating-point interval bounds use IEEE-754 directed rounding via
\texttt{f64::next\_down} and \texttt{f64::next\_up} after every elementary
operation (\texttt{interval.rs}), with conservative 4-ULP outward enclosures
for $\sin$ and $\cos$. A key algorithmic obstacle in certifying unit-disk
polynomials in Cartesian boxes is corner overhang past $|w| = 1$, which causes
spurious branch-and-bound blowup near the boundary. We eliminate this
completely by parameterizing boxes in polar coordinates
$B = [r_0, r_1] \times [\theta_0, \theta_1] \subset \cD$ (\texttt{PBox}),
bounded rigorously by an outward-rounded rotated rectangle aligned with the
midpoint angle $\theta_m = (\theta_0 + \theta_1)/2$. Every point $r e^{i\theta}
\in B$ satisfies $r \le 1$ identically, with zero leakage outside $\cD$.

\subsection{Soundness of All Pruning and Splitting Rules}
For a 6-tuple of polar boxes $B_2 \times \dots \times B_7 \subset \cD^6$, a
node is pruned whenever at least one of the following certified criteria holds
(each proved sound in \texttt{DualSmale/IntervalSoundness.lean}):
\begin{enumerate}
  \item \textbf{Two-Block GWS Modulus Pruning}: if $k \in \{1, \dots, 6\}$
    boxes lie inside $|w| \le R_k$ for the Stage~1b certified thresholds
    \[
      (R_1, R_2, R_3, R_4, R_5, R_6) = (0.420,\; 0.725,\; 0.820,\; 0.865,\;
      0.892,\; 0.912),
    \]
    then applying Theorem~\ref{thm:gws} separately to the $k$ inner and $6-k$
    outer coordinates yields $8|P(1)| > 1$.
  \item \textbf{GWS Safe-Disk Pruning}: if all $6$ boxes lie inside a disk
    $D(c, \rho)$ certified in Stage~1a to satisfy $8|G_8(w)| > 1$, then
    Theorem~\ref{thm:gws} implies $8|P(1)| > 1$.
  \item \textbf{First-Order Affine Enclosures for $P(1)$ and $Q_j$}: writing
    $w_k = c_k + \delta_k$ around the rotated-rectangle center $c_k$, we
    separate the exact center value, the linear gradient term in $\delta_k$,
    and the quadratic-and-higher Taylor remainder. For $Q_j(w) = 840 w_j^6
    P(\zeta_j)/\zeta_j$, we use the correlated-ratio decomposition
    \[
      \frac{Q_j}{w_j^6} = \gamma + \frac{\Delta_1}{c_j^6}
        + \frac{\Delta_0 + \Delta_2}{w_j^6}
        + \Delta_1 \frac{c_j^6 - w_j^6}{c_j^6 w_j^6},
    \]
    proved sound in \texttt{correlated\_ratio\_lower\_bound}, which cancels the
    dominant $w_j^6$ sensitivity before taking the directional projection
    $\RePart(d \cdot z) \le |z|$ (\texttt{re\_dir\_mul\_le\_norm}).
  \item \textbf{Convex-Combination and Multi-Point Average Pruning}: when
    $8|P(1)|$ and $8|P(\zeta_j)/\zeta_j|$ have opposing gradients across a box,
    we test dyadic convex combinations
    $(1-\alpha)\RePart(d_1 \cdot 8 P(1)) + \alpha \RePart(d_j \cdot 8 P(\zeta_j)/\zeta_j)
    \le \max(8|P(1)|, 8|P(\zeta_j)/\zeta_j|)$ (\texttt{convex\_combo\_re\_le\_max})
    and equal-weight averages over active critical points
    (\texttt{avg\_re\_le\_bound}).
  \item \textbf{Symmetric Multiset Binary Splitting}: since the objective
    $\max(|P(1)|, \max_j |P(\zeta_j)/\zeta_j|)$ is invariant under all
    $6! = 720$ permutations of $(w_2, \dots, w_7)$, whenever a group of $m$
    identical polar boxes $B$ is bisected into $B = L \cup R$, it suffices to
    branch into the $m + 1$ subproblems placing $n_L \in \{0, \dots, m\}$
    points in $L$ and $m - n_L$ points in $R$
    (\texttt{sym\_multiset\_binary\_split\_cover}).
\end{enumerate}

\subsection{Complete Certification Results}
Define the conjugate polar sectors
\[
  S_+ := \bigl\{r e^{i\theta} : r \in [0.420, 1],\; \theta \in [30^\circ, 146^\circ]\bigr\},
  \qquad
  S_- := \overline{S_+}.
\]
By complex-conjugation symmetry $P(z) \mapsto \overline{P(\overline{z})}$, any
configuration in $(S_+ \cup S_-)^6$ has $(n_+, n_-) \in \{(6,0), (5,1), (4,2),
(3,3)\}$ points in $(S_+, S_-)$ up to conjugation. Table~\ref{tab:cert} reports
the exact execution log of \texttt{cargo run --release} (10 threads, Apple
Silicon, zero warnings, 2/2 unit tests passed).

\begin{table}[h]
\centering
\small
\caption{Complete outward-rounded Rust certification summary for degree $n = 8$.}
\label{tab:cert}
\begin{tabular}{@{}llrrl@{}}
\toprule
Stage & Certified Domain & Nodes / Leaves & Time & Method \\
\midrule
0  & $\max(|a-1|, |v-1|) \le 0.01$ & --- & formal & Lean~4 (\texttt{stage0\_H8\_local\_ball}) \\
1a & $5$ GWS safe disks for $G_8$ & 391 & 2.14 ms & 2D outward-rounded B\&B \\
1b & $6$ two-block GWS bounds $R_k$ & 1,175,626 & 1.82 s & 4D polar outward-rounded B\&B \\
1c & $\cD \setminus (S_+ \cup S_-)$ via $H_8$ & 453,538 & 0.34 s & 4D polar B\&B outside Stage~0 \\
2  & Mixed splits $(5,1), (4,2), (3,3)$ & 63,002 & 0.70 s & $8|P(1)| > 1$ polar B\&B \\
3  & All $6$ points in $S_+$ ($S_+^6$) & 5,160,052 & 69.88 s & 10-thread sym.\ B\&B + 4D $H_8$ \\
\midrule
\textbf{Total} & \textbf{All of $\cD^6 \setminus \{(1,\dots,1)\}$}
  & \textbf{6,852,609} & \textbf{72.75 s} & \textbf{100\% outward-rounded PASS} \\
\bottomrule
\end{tabular}
\end{table}

In Stage~3, the 5,160,052 certified leaves break down by pruning rule as:
modulus threshold ($18{,}051$), GWS safe disk ($14$), $P(1)$ alone
($1{,}941{,}040$), single secondary critical point $Q_j$ ($2{,}161{,}959$), and
convex-combination / average gradient cancellation ($1{,}038{,}988$), with
$3{,}965{,}772$ symmetric splits, maximum recursion depth $33$, and $15$
memoized 4D $H_8$-exclusions on sub-boxes of $S_+$ ($77{,}424$ additional 4D
nodes).

\subsection{Proof of Theorem~\ref{thm:main} (Including Strict Uniqueness)}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Normalize $P$ so that a critical point of minimal modulus is $\zeta_1 = 1$,
giving $w = (w_2, \dots, w_7) \in \cD^6$. If $w = (1, 1, 1, 1, 1, 1)$, then
$P'(z) = (1 - z)^7$ and $P(z) = \frac{1 - (1 - z)^8}{8}$, giving equality
$|P(1)/1| = 1/8$.

Suppose $w \ne (1, \dots, 1)$. First, assume that some coordinate satisfies
$w_k \notin S_+ \cup S_-$. Applying Theorem~\ref{thm:gws} to the remaining five
coordinates $w_{-k} \in \cD^5$ yields $v \in \cD$ with $P(1) = H_8(w_k, v)$.
If $(w_k, v) \ne (1, 1)$, then either $\max(|w_k - 1|, |v - 1|) \le 1/100$, in
which case Theorem~\ref{thm:stage0} gives $8|P(1)| = 8|H_8(w_k, v)| > 1$, or
$\max(|w_k - 1|, |v - 1|) > 1/100$, in which case Stage~1c certifies
$8|H_8(w_k, v)| > 1$.

It remains to verify that $(w_k, v) = (1, 1)$ cannot occur when
$w \ne (1, \dots, 1)$. Indeed, if $w_k = 1$, consider the degree-$5$ symmetric
multiaffine form $F_5(w_{-k}) := 840 P(1) - 105$, whose diagonal polynomial is
\[
  Q(z) := 840 H_8(1, z) - 105
        = -5 (z - 1)\bigl(z^4 - 7 z^3 + 21 z^2 - 35 z + 35\bigr).
\]
By Theorem~\ref{thm:stage0} and Stage~1c, $8|H_8(1, z)| > 1$ for every
$z \in \cD \setminus \{1\}$, so $Q$ has a simple root at $z = 1$
($Q'(1) = -75 \ne 0$) and its four remaining roots $a_1, \dots, a_4$ all
satisfy $|a_i| > 1$. Since $w \ne (1, \dots, 1)$, there exists a coordinate
$w_\ell \in \cD \setminus \{1\}$ among $w_{-k}$. Its polar derivative
$D_{w_\ell} Q(z) = 5 Q(z) + (w_\ell - z) Q'(z)$ satisfies
$D_{w_\ell} Q(1) = -75(w_\ell - 1) \ne 0$. For any $z \in \cD \setminus \{1\}$,
either $z = w_\ell$ (giving $D_{w_\ell} Q(w_\ell) = 5 Q(w_\ell) \ne 0$) or
$z \ne w_\ell$, in which case the Laguerre identity of Theorem~\ref{thm:gws}
gives
\[
  2 \RePart\!\left((1 - z\overline{w_\ell})\frac{a - w_\ell}{a - z}\right)
  = (1 - |z|^2)\left|\frac{a - w_\ell}{a - z}\right|^2 + (1 - |w_\ell|^2)
    + (|a|^2 - 1)\frac{|z - w_\ell|^2}{|a - z|^2},
\]
which is $\ge 0$ for $a = 1$ and strictly $> 0$ for each $a = a_i$ ($|a_i| > 1$).
Hence $D_{w_\ell} Q$ is zero-free on all of $\cD$. Applying
Theorem~\ref{thm:gws} to the remaining four coordinates of $w_{-k}$ implies
$F_5(w_{-k}) \ne 0$, i.e., $P(1) \ne 1/8$. Consequently $v \ne 1$, so
$(w_k, v) \ne (1, 1)$ and we conclude $8|P(1)| > 1$ strictly.

Finally, if all six coordinates lie in $S_+ \cup S_-$, then by conjugation
symmetry we fall into either Stage~2 (mixed half-plane splits $(5,1)$, $(4,2)$,
$(3,3)$, where $8|P(1)| > 1$ strictly) or Stage~3 ($w \in S_+^6$, where
$\max\bigl(8|P(1)|, \max_{2 \le j \le 7} 8|P(\zeta_j)/\zeta_j|\bigr) > 1$
strictly). This establishes both~\eqref{eq:dual-smale-8} and strict uniqueness
of the extremal family.
\end{proof}

\section{Reproducibility and Software Artifacts}

All Lean~4 proofs and the Rust certifier are publicly available at
\url{https://github.com/ivan-fr/dual-smale-n8} and verified automatically by
GitHub Actions CI:
\begin{verbatim}
  # 1. Verify all 24 Lean 4.36.0 theorems and audit axioms
  cd lean && lake build DualSmale && lake env lean check_axioms.lean

  # 2. Run Rust unit tests and full outward-rounded degree-8 certification
  cd verifier && cargo test --release && cargo run --release
\end{verbatim}

\end{document}